\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb}
\usepackage[margin=27mm]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\newcommand{\tightlist}{\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}}
\title{Named iterates and a variable base: limits of arithmetic recovery}
\author{Etsuo Kato}
\date{31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We compare two ways of presenting Kneser tetrations on the positive half-line. A single evaluation relation with a variable base defines the positive integers and real arithmetic. Even when all graphs are named separately, the resulting structure cannot define an infinite linear order. We ask whether the named graphs can define successor.

For increasing analytic bijections from the positive half-line onto a common right ray, all with positive derivative, a nonconstant analytic map is definable with parameters exactly when one finite composition of the maps and their partial inverses realizes it on the entire half-line. For a jointly analytic family, either the target is a common integer iterate or, in each finite arity, the exceptional tuples lie in a meagre Borel null set. For successor, each Kneser base has at most countably many exceptional partners. A dense family of continuum cardinality can fail to define successor.

Any word equal to successor on a tail has equally many forward and inverse letters. Counting these as steps of \(+1\) and \(-1\), respectively, we prove that the width \(W\) of the height walk of any such word of length \(2n\) satisfies \(3\le W\le n-4\). Thus every such word has length at least fourteen. The key step uses the nowhere analytic periodic drift between distinct bases to show that some boundary between consecutive heights must be crossed upwards at least four times after reduction.
\end{abstract}

\section*{1. Which data are available?}

All definability is first-order. Analytic means real analytic. Let \(D=(0,\infty)\), \(\eta=e^{1/e}\) and \(B=(\eta,\infty)\). Write \(\sigma(t)=t+1\). For \(b\in B\) we restrict Kneser's \(T_b\) to \(D\) and its inverse \(A_b\) to \((1,\infty)\). The analytic continuation to \((-2,\infty)\) satisfies

\[
T_b(0)=1,\qquad T_b(t+1)=b^{T_b(t)},\qquad T_b(-1)=0,\qquad T_b(1)=b.
\]

The family is jointly analytic with strictly positive height derivative {[}2, Theorem D and the preceding normalization{]}. The restricted range is \((1,\infty)\) by monotonicity and unboundedness (the integer orbit increases without a finite fixed point since \(\ln b>\max_{x>0}\frac{\ln x}{x}\)). Superscripts on maps denote iterates, with negative powers denoting partial inverse iterates. Only the restricted graphs enter our structures.

We distinguish

\[
\mathcal N_I=(D;(G_b)_{b\in I}),\quad G_b(t,y)\iff T_b(t)=y,
\]

for any \(I\subseteq B\), and

\[
\mathcal V=(D;\mathrm{Tet}),\quad
\mathrm{Tet}(b,t,y)\iff b\in B\ \land\ G_b(t,y).
\]

There are no arithmetic or order symbols. The indexing in \(\mathcal N_I\) is external. In \(\mathcal V\) the first argument can be quantified. By {[}2, Theorem F{]}, \(\mathcal V\) defines order, addition, multiplication, successor and exponentiation without parameters. Moreover, \(\mathcal V\) defines the positive integers without parameters and has undecidable theory. For \(X\subseteq D^n\), parameter-free definability in \(\mathcal V\) coincides with parameter-free definability in \((\mathbb R;+,\cdot,\mathbb Z)\) {[}3, Theorems B--C{]}.

In \(\mathcal N_I\) each formula uses a finite list of graphs, even for \(I=B\). Section 2 extracts a finite list of possible outputs from locality. Section 4 uses analyticity near the left end of the domain to reduce this list to a single word, then varies the bases to bound the exceptional sets. Section 5 gives restrictions valid for every tuple. Section 6 can be read separately after Section 5. It uses a further analytic input to constrain successive crossing counts (Proposition 21) and sharpen the width bound (Theorem 22). Section 7 compares individual returns and sharpens the bound again (Theorem 27). Proposition 28 gives a recursive sufficient condition for exclusion with no cap on crossing counts.

\section*{2. Locality for unary graphs}

The order obstruction is classical. Unary predicates and graphs of partial injections are mutually algebraic relations (fixing either coordinate of a graph leaves at most one choice). Thus every atomic relation belongs to the mutually algebraic reduct. Closure under Boolean operations and projection puts every definable relation in that reduct {[}5, Proposition 2.7, Definition 2.9 and Corollary 3.4{]}, and its theory is weakly minimal and trivial. In particular it is stable. We give the direct locality argument in one variable because it also controls functions. For related elimination methods on finite structures of bounded degree see {[}6{]}.

In a relational structure two distinct vertices of the Gaifman graph are adjacent if they occur together in an atomic tuple. Distance between components is infinite. The type of a radius-\(r\) ball is the rooted isomorphism class of the induced structure, including all unary colors, on vertices at distance at most \(r\). A word is a finite composition, read from right to left, of named maps and partial inverses. Its length counts letters. Its domain consists of inputs for which every step is defined. The empty word is the identity.

\subsection*{Lemma 1. Neighborhoods of pairs}

In a fixed bounded-degree structure in a finite relational language, for every binary formula with finitely many parameters there exists \(r\) such that its truth at \((x,y)\) is determined by the induced structure on \(B_r(x)\cup B_r(y)\) with both roots marked in order, up to isomorphism. Parameters are recorded by singleton colors. If the distance exceeds \(2r+1\), the ordered pair of separate ball types suffices.

\textbf{Proof.} Replace each parameter by a variable quantified against its singleton predicate. By the formula version of Gaifman's locality theorem {[}1{]}, the result is a Boolean combination of basic local sentences and formulas local around the free variables. In this fixed structure the sentences have fixed truth values. Take a common upper bound \(r\) for the local radii. An isomorphism of the marked union preserves every such test, since all shorter paths from either root and their witnessing tuples are already present. Distant balls are disjoint and no relation tuple connects them. Their separate rooted isomorphisms give an isomorphism of the combined neighborhoods, preserving all the local tests. Bounded degree and finite vocabulary give only finitely many ball types at each fixed radius. \(\square\)

\subsection*{Theorem 2. No order and a restriction on functions}

Let an infinite set carry any family of separately named graphs of partial injective unary functions and any unary predicates. Parameters are allowed.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  No infinite interpretable set admits a definable strict linear order, including any infinite definable subset of a finite Cartesian power.
\item
  For every definable partial unary function \(s\) there is a finite subfamily, a length bound \(m\) and a finite set \(E\) such that every \(x\) in its domain satisfies

  \[
  s(x)\in E\quad\text{or}\quad s(x)=w(x)
  \]

  for some word \(w=w_x\) defined at \(x\) of length at most \(m\) in those maps and their partial inverses. The empty word is allowed. If \(s\) has finite fibers, only finitely many inputs require the first alternative.
\end{enumerate}

\textbf{Proof.} A formula uses finitely many symbols. In that reduct \(k\) graphs give degree at most \(2k\). For part 1, an order on a definable quotient would pull back to a formula with arbitrarily long finite ordered patterns on representatives, contradicting stability. In the one-variable case there is a direct proof. One ball type for the order formula occurs infinitely often in the proposed ordered subset. Since the sizes of \((2r+1)\)-balls are uniformly bounded, two such points are farther apart than \(2r+1\). Swapping the roots preserves its truth by Lemma 1, a contradiction.

For part 2 apply Lemma 1 to the graph. Suppose \(y=s(x)\) lies outside the ball of radius \(m=2r+1\) about \(x\). If the type of \(y\) occurs more often than the maximum size of an \(m\)-ball plus one, another point of that type is also outside this ball. This contradicts functionality. The union of the rare types is finite and may serve as \(E\). Inside the ball, follow a shortest path. Each edge applies a function or its partial inverse. Finite fibers give the last claim. \(\square\)

\subsection*{Corollary 3. Arithmetic operations}

No \(\mathcal N_I\) defines the ordinary order, addition, multiplication or binary exponentiation, even with parameters.

\textbf{Proof.} Addition gives order by positive differences. Multiplication with the available range \((1,\infty)\) gives order by ratios whenever \(I\) is nonempty. For binary exponentiation one may name a base \(a>1\) and use \(x^y\) to define multiplication by \((a^x)^y=a^z\). For \(I=\varnothing\) adjoin one graph and use the same obstruction. \(\square\)

\subsection*{Proposition 4. Exact local test for partial functions}

In Theorem 2 a partial unary function with finite fibers is definable with parameters if and only if, outside a finite set of inputs, its behavior is specified by one instruction per rooted ball type. An instruction either leaves the function undefined or applies a fixed word defined at every nonexceptional input of that type. Use a common radius in a finite reduct with finitely many singleton colors.

\textbf{Proof.} Apply Theorem 2 and take balls of radius \(m+r+1\), where \(r\) is from Lemma 1 for the graph. Each such ball determines all endpoints of words of length at most \(m\) and the induced union of the two radius-\(r\) balls about the root and each endpoint. By Lemma 1 it determines which endpoints satisfy the graph formula. Select the first successful word in a fixed enumeration, or the undefined instruction if none succeeds. A wrong instruction is possible only on the finite preimage of \(E\).

Conversely, describe each finite ball by listing its vertices, its complete induced diagram and exhaustion by bounded paths from the root. There are finitely many types. Express each composition by existentially quantifying its intermediate vertices. Exclude the exceptional inputs and add their defined graph pairs using parameters. This direction needs no fiber bound. \(\square\)

This criterion does not require the inputs to be real numbers. It explains why failure to define order alone cannot settle the successor question. A named successor graph is itself a bounded-degree example.

\section*{3. A single tetration}

\subsection*{Proposition 5. A fixed base never suffices for successor}

For every \(b\in B\), the graph of \(\sigma\) is undefinable in \(\mathcal N_{\{b\}}\), even with finitely many parameters.

\textbf{Proof.} Put \(T=T_b\). Each \(u\in(0,1]\) starts a ray \(u,T(u),T^2(u),\ldots\) with no predecessor at its initial point. Injectivity makes the rays pairwise disjoint and prevents additional edges into them. There may be other components. Exchanging two rays level by level fixes the remaining structure.

For \(0<u<\min(1,b-1)\) put \(v_0=A_b(1+u)\in(0,1)\). On some open subinterval \(v_0\ne u\). Otherwise real analyticity would imply \(T(t)=t+1\) throughout \(D\), contrary to the recurrence. Choose \(u\) there whose ray contains no parameter, and choose another such root \(v\) distinct from \(u,v_0\). Exchange the \(u\) and \(v\) rays. This fixes \(1+u=T(v_0)\) and moves \(u\), contradicting preservation of successor. \(\square\)

\section*{4. Analytic words and generic parameters}

Fix \(c_0\ge0\). Each generator is an increasing analytic bijection \(D\to(c_0,\infty)\) with positive derivative. Two maps have the same germ at infinity if they agree on some right ray. Fix a \textbf{nonconstant} analytic map \(s:D\to D\).

\subsection*{Proposition 6. A single global word}

For any collection of these generators, the following are equivalent.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The separately named graphs define \(s\) with parameters, possibly in the presence of arbitrary unary predicates.
\item
  Some word is defined on all of \(D\) and equals \(s\) there.
\item
  The graphs alone define \(s\) without parameters.
\end{enumerate}

\textbf{Proof.} Every word is analytic on an open ray \((d,\infty)\) with \(d\ge0\), increasing and unbounded there. This follows inductively since applying an inverse only requires the previous value to exceed \(c_0\), and the inverse is analytic by the inverse function theorem.

Assume 1. Take the finite word list and finite output set \(E\) of Theorem 2. Choose \(\epsilon>0\) smaller than every strictly positive left endpoint in the list, or take \(\epsilon=1\) if there are none. Only words defined throughout \(D\) can contribute on \((0,\epsilon)\). The set \(s^{-1}(E)\) is at most countable since each level set is discrete. Unless a total word equals \(s\) identically, each remaining difference has isolated zeros, hence at most countably many. Their union cannot cover the interval. This proves 2. Composition of the graphs and their converses proves 3, which implies 1. \(\square\)

The nonconstancy assumption is essential. A constant map is definable with one parameter, whereas every word is injective. Thus for the stated targets a germ identity is necessary. A word agreeing on a tail need not itself be total. For instance, \(F_a F_a^{-1}\) represents the identity only on \((c_0,\infty)\) when \(c_0>0\). The proof uses no joint dependence on a parameter.

\subsection*{Theorem 7. Diagonal dichotomy}

Let \(J\) be a nonempty open interval and let \((a,x)\mapsto F_a(x)\) be jointly analytic on \(J\times D\), with each \(F_a\) as above. Exactly one alternative holds.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Some \(n\in\mathbb Z\) satisfies \(F_a^n=s\) on all of \(D\) for every \(a\in J\). Every nonempty tuple defines \(s\) without parameters.
\item
  For every \(k\ge1\), the tuples in \(J^k\) admitting any word with germ \(s\) lie in a countable union of proper analytic zero sets on open boxes. This Borel cover is meagre and Lebesgue null. In particular it covers all tuples defining \(s\) with parameters.
\end{enumerate}

\textbf{Proof.} We first establish the uniform domain and analyticity needed to test a word at a fixed input. The map \((a,x)\mapsto(a,F_a(x))\) is bijective onto \(J\times(c_0,\infty)\) with invertible differential. Its local analytic inverses agree, so \((a,y)\mapsto F_a^{-1}(y)\) is jointly analytic. Each word is therefore jointly analytic in the tuple and input on its open domain.

For a compact interval \(K\subset J\) and \(M>c_0\) put

\[
H_K(M)=1+\max_{a\in K}\{M,F_a(M),F_a^{-1}(M)\}.
\]

Every letter at an input above \(H_K(M)\) is defined and returns a value above \(M\). Iterating this bound once per letter gives a common tail for a word over \(K^k\).

\textbf{Diagonal witnesses.} Suppose 1 fails. For every integer \(n\) there is \(a_n\in J\) where \(F_{a_n}^n\) differs from \(s\) as a germ. Indeed, for \(n\ge0\) or \(c_0=0\), germ equality implies equality on \(D\) by analyticity. For \(n=-p<0\) and \(c_0>0\), \(F_a^p\) maps \(D\) onto \((d,\infty)\) with \(d\ge c_0\) (take the increasing limit at zero). Germ equality would give \(s=(F_a^p)^{-1}\) on this ray, forcing \(s(d)=0\) by continuity, impossible.

\textbf{One test per word and box.} Fix a word \(w\) in \(k\) symbols and their inverses. Let \(n\) count forward letters minus inverse letters. On the diagonal its germ reduces by cancellation to \(F_a^n\). Choose nested compact intervals \(K_j\subset J\) whose interiors exhaust \(J\) and all contain \(a_n\) in their interiors. On the common tail for \(K_j^k\) choose \(x_{w,j}\) where the diagonal word at \(a_n\) differs from \(s\). Then

\[
\mathbf a\longmapsto w_{\mathbf a}(x_{w,j})-s(x_{w,j})
\]

is analytic on \((\operatorname{int}K_j)^k\) and nonzero at the diagonal witness. Any germ equality there gives a zero by the identity theorem on the common tail. This proper zero set is relatively closed with empty interior and null by {[}4{]}. Its closure in \(J^k\) adds at most points on the box boundary, so it is nowhere dense in \(J^k\). Taking the countable union over boxes and words proves 2 by Proposition 6. The alternatives exclude each other since a nonempty open interval is not null. \(\square\)

\subsection*{Corollary 8. Generic Kneser tuples}

For each fixed nonconstant analytic \(s:D\to D\) other than the identity and every \(k\ge1\), outside a meagre null subset of \(B^k\) no word has germ \(s\) and the graphs do not define \(s\) even with parameters.

\textbf{Proof.} Apply {[}2, Theorem D{]} with \(c_0=1\). Negative iterates are not total. For \(n\ge1\), \(T_b^n(1)\ge b\) by monotonicity, so these values cannot equal the fixed \(s(1)\) for all \(b\). The zeroth iterate is the identity. Apply Theorem 7. \(\square\)

The exceptional cover depends on \(s\). For example, each tuple defines its own first generator.

\subsection*{Corollary 9. Sections and large dense families}

Call a set of bases safe for \(s\) if no word over it has germ \(s\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  If a nonempty finite set is safe for \(s\), adjoining one base preserves this property except for at most countably many choices.
\item
  For every \(b\in B\), at most countably many \(a\in B\) allow \(\mathcal N_{\{b,a\}}\) to define \(\sigma\) with parameters.
\item
  For each target in Corollary 8 there is a dense safe \(I\subset B\) of cardinality \(2^{\aleph_0}\). For \(\sigma\) it can contain any prescribed single base.
\end{enumerate}

\textbf{Proof.} For 1, fix a word with one new variable base. Exhaust \(B\) by interiors of nested compact intervals containing the old bases in their interiors. Substitute one old base for the new one. Safety supplies an input on each common tail where the difference from \(s\) is nonzero. As in Theorem 7, the resulting one-variable analytic test has at most countably many zeros. Count the words and intervals.

For 2, each singleton is safe for \(\sigma\). Its words reduce as germs to integer iterates. Negative powers are excluded by the endpoint argument of Theorem 7. Positive powers grow faster than linearly. Indeed \(T_b(n)\to\infty\) and eventually \(T_b(n+1)>2T_b(n)\) by the recurrence, whence \(T_b(t)/t\to\infty\) by monotonicity. The zeroth power also fails. By Proposition 6, definability implies that some word has the required germ. This gives another proof of Proposition 5 and proves 2 by part 1.

For 3, choose a safe singleton by Corollary 8 or start with the prescribed base for \(\sigma\). Add distinct bases by recursion for \(\mathfrak c=2^{\aleph_0}\) stages, meeting a countable basis of open intervals in the first \(\omega\) stages. At stage \(\alpha<\mathfrak c\) exclude the old points and the forbidden extensions for each nonempty finite subset already chosen. Their union has cardinality at most \(\max(\aleph_0,|\alpha|)<\mathfrak c\) by part 1. Every open interval has \(\mathfrak c\) points. Safety persists at limits since each word is finite. Proposition 6 now excludes definability, and a countable dense subfamily gives the countable version as well. \(\square\)

\section*{5. Restrictions on exceptional words}

Call a word reduced if it has no adjacent mutually inverse letters. Read a word from right to left, starting at height zero. Add one for each \(T\) and subtract one for each \(A\). Call the word \textbf{balanced} if its final height is zero. Its \textbf{width} is the maximum height minus the minimum, including the initial height. A \textbf{run} is a maximal block of letters of one direction, regardless of base.

\subsection*{Theorem 10. Balance and minimum width}

Every word with germ \(\sigma\) is balanced and has width at least three. These conclusions also apply after cancellation of adjacent inverse pairs as germs.

We prove balance by comparison at infinity. For width we use a common orbit segment of all bases. Theorem 14 will give an upper bound on the width by counting visits to the minimum and traversals of the upper levels.

\textbf{Proof.} \textbf{Balance.} We use the bounded drift \(A_bT_c(x)=x+O(1)\), a consequence of {[}3, Theorem A{]}. We give a direct proof of this weaker estimate. Choose \(\Lambda>1\) with \(\Lambda\ln b>\ln c\). For \(X\) sufficiently large and \(Y\ge \Lambda X\) we have \(b^Y\ge \Lambda c^X\). Choose a sufficiently large integer \(N\) and then an integer \(m\) with \(T_b(N+m)\ge \Lambda T_c(N+1)\). The comparison persists at every integer \(n\ge N\) by the recurrence. For \(n\le x<n+1\) it gives \(T_c(x)\le T_b(x+m)\). Interchanging the bases and shifting the argument supplies the opposite bound, so applying \(A_b\) proves the estimate.

Fix a reference tetration \(T_*\) and put \(A_*=T_*^{-1}\). Both \(A_bT_*(x)\) and \(A_*T_b(x)\) equal \(x+O(1)\). Thus for all bases in the word, with a common \(C>0\) and sufficiently large \(x\),

\[
T_*(x-C)\le T_b(x)\le T_*(x+C),\qquad
x-C\le A_bT_*(x)\le x+C.
\]

For fixed \(j\ge1\) and \(d\in\mathbb R\) the gap \(T_*^j(u+d+1)-T_*^j(u+d)\) tends to infinity. For \(j=1\) use the recurrence. Inductively the inner gap eventually exceeds one, so monotonicity reduces the claim to the first case.

Start at \(t=T_*^m(u)\) with \(m\) larger than the length. After \(L\) steps let \(h\) be \(m\) plus the current height. The current value \(v\) satisfies

\[
T_*^h(u-L)\le v\le T_*^h(u+L).
\]

This holds initially. For a forward step the upper estimate is

\[
T_b(v)\le T_*(v+C)\le T_*(T_*^h(u+L)+C)
\le T_*^{h+1}(u+L+1).
\]

Before an inverse step \(h\ge2\), so

\[
A_b(v)\le A_bT_*(T_*^{h-1}(u+L))
\le T_*^{h-1}(u+L)+C\le T_*^{h-1}(u+L+1).
\]

For the lower bounds use \(u-L\) and subtract \(C\), absorbing it by moving to \(u-L-1\) via the same gap estimate. Only finitely many steps are involved. If the final \(h>m\), then \(T_*^{h-m}(u-L)>u+1\) eventually by the superlinear growth in Corollary 9. The lower bound then exceeds \(t+1\) by the gap estimate. If \(h<m\), then \(T_*^{m-h}(u)>u+L\) eventually and the upper bound is below \(t\). Thus \(h=m\).

\textbf{Width.} For the rest of this section and Sections 6--7 we use the analytic extensions \(T_b:(-2,\infty)\to\mathbb R\) and \(A_b:\mathbb R\to(-2,\infty)\), both increasing bijections with positive derivative {[}2, Theorem D and Section 7{]}. The recurrence gives \(T_b(x)=\log_b T_b(x+1)\), hence \(T_b(x)\to-\infty\) as \(x\downarrow-2\). In these extended coordinates the recurrence gives the Abel identity \(A_a(a^y)=A_a(y)+1\) for every \(a\in B\) and \(y\in\mathbb R\). We use these extensions only to test identities of germs. They do not enlarge the named graphs.

Suppose the minimum height is \(\mu\) and the width is at most two. Start at \(p=-1-\mu\). At each step the value is \(p\) plus the height, since all bases carry \(-1\) to \(0\) and \(0\) to \(1\) and the inverse steps reverse these moves. All values lie in \(\{-1,0,1\}\). By monotonicity every step is defined on the entire input ray \([p,\infty)\) and, by openness, also slightly to its left. Balance gives \(w(p)=p\), contradicting the analytic continuation of \(w(t)=t+1\). In particular arbitrary products of transitions \(A_bT_c\) and their inverses are excluded. \(\square\)

For the transitions between bases, Justus {[}8, Proposition 6.1, equation (33){]} records the identities

\[
A_bT_b=\mathrm{id},\qquad (A_bT_c)^{-1}=A_cT_b,\qquad
(A_bT_c)\circ(A_cT_d)=A_bT_d.
\]

They follow by cancelling \(T_c A_c\) on its domain. They hold both on \(D\) and for the extended transitions on \((-2,\infty)\). The width argument also covers products in which the intermediate bases do not match.

\subsection*{Lemma 11. Endpoint estimates}

For a single tetration, Justus {[}8, Proposition 7.1 and Corollary 7.2{]} gives the leading logarithmic expansion at \(-2\) and its first correction. Proposition 7.3 of {[}8{]} compares the leading terms for two bases. We spell out the change of input and the effect of a subsequent inverse letter.

Write \(X\) for a function analytic near \(u_0\) with \(X(u_0)=-2\) and \(X'(u_0)>0\). For \(\delta=u-u_0\downarrow0\) we have

\[
T_c(X(u))=\frac{\ln\delta}{\ln c}+\kappa+O(\delta),\qquad
A_aT_c(X(u))=-2+C_0\delta^{\ln a/\ln c}(1+o(1)),
\tag{5.1}
\]

where \(\kappa=\log_c(T_c'(-1)X'(u_0))\) and \(C_0=A_a'(0)a^\kappa>0\).

\textbf{Proof.} The recurrence and Taylor expansion give

\[
c^{T_c(X(u))}=T_c(X(u)+1)=T_c'(-1)X'(u_0)\delta+O(\delta^2).
\]

Taking \(\log_c\) proves the first formula. With \(y=T_c(X(u))\) this yields \(a^y=a^\kappa\delta^{\ln a/\ln c}(1+O(\delta))\). Now \(A_a(y)=A_a(a^y)-1\) and \(A_a(z)=-1+A_a'(0)z+O(z^2)\) at zero give the second formula. \(\square\)

\subsection*{Lemma 12. Comparing inner letters at infinity}

If \(U(t),V(t)\to\infty\) as \(t\to\infty\) and \(U-V=O(1)\), then \(A_a(U)-A_b(V)=O(1)\) for arbitrary bases. If \(T_a(t+d)-T_b(t)=O(1)\) with \(d\in\{0,1,-1\}\), then \(a=b\) and \(d=0\).

\textbf{Proof.} For large \(V\), \(\log_a V<U<a^V\). Applying \(A_a\) bounds the difference from \(A_a(V)\) by one. Also \(A_a(V)-A_b(V)=O(1)\) by the drift estimate in Theorem 10 with \(x=A_b(V)\), so \(V=T_b(x)\).

For the second statement set \(X=T_a(t+d)\) and \(Y=T_b(t)\). Both \(X-Y\) and, by shifting \(t\) by one, \(a^X-b^Y\) are bounded. Thus \(X/Y\to1\) and \(a^X/b^Y\to1\). Taking logarithms of the latter ratio and dividing by \(Y\) yields \(\ln a=\ln b\). A nonzero unit shift now contradicts the divergent unit gap from Theorem 10. \(\square\)

\textbf{Terminology for closed walks.} An \emph{excursion} at a level starts and ends there and never goes below it. It may be empty and may include fixed translations \(\tau_s(t)=t+s\) of height increment zero. A \emph{first return} starts with an ascent, ends with a descent and stays strictly above its starting level in between. Thus each excursion splits into first returns and translations at its own level. For a successor word we close the walk from \(x+1\) to \(x\) by a single translation \(\tau_{-1}\) called the \emph{mark}. It records the original cut and adds no visit. Traversing a path backwards inverts its map, including the sign of any translation.

\subsection*{Lemma 13. Visits to the minimum and the upper levels}

For a balanced word, close the height walk into a cycle, counting its initial and terminal vertices only once. Renumber levels from \(0\) to the width \(W\). Let \(u_i\) count upward crossings from \(i-1\) to \(i\). There are equally many downward crossings of each edge, so \(\sum_i u_i=n\) for length \(2n\).

If a reduced word has germ \(\sigma\), then

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(u_1\ge2\),
\item
  the numbers \(u_2,\ldots,u_W\) cannot all be one.
\end{enumerate}

\textbf{Proof.} Keep the mark in the cycle. All intermediate values are continuous increasing functions tending to infinity, so any vertex value can serve as a variable on a tail. We never assume that rotating a word preserves its germ.

\textbf{Excursions.} A path returning to its starting level without going below it sends \(t\) to \(t+O(1)\), even with finitely many fixed translations inserted. Induct on the number of nontranslation steps. Ignore initial translations at bounded cost in the input. The first ascent \(T_a\) is followed up to the first return by a path at or above the next level and a descent \(A_b\). The inner path sends \(y=T_a(t)\) to \(y+O(1)\) by induction. Lemma 12 gives \(A_b(y+O(1))=A_a(y)+O(1)=t+O(1)\). Apply induction to the remaining path.

\textbf{One minimum.} If \(u_1=1\), traverse from the minimum via \(T_f\), an excursion at level one, and \(A_g\). If the mark is in the excursion, \(T_f(t)-T_g(t)=O(1)\), forcing \(f=g\) by Lemma 12. These letters cancel at the unmarked minimum. If the mark is at the minimum, \(T_f(t)-T_g(t+1)=O(1)\), also impossible by Lemma 12.

\textbf{One passage through each upper level.} Suppose \(u_2=\cdots=u_W=1\). There is a single excursion from level one straight up to the maximum and straight back. Compare it to the complementary path traversed backwards between the same two level-one vertices. The latter is a product of pairs \(T_x A_y\), each an analytic diffeomorphism of \(\mathbb R\). A translation between pairs or at an end is regular. Inside a pair, \(T_x\tau_1 A_y\) is analytic on \(\mathbb R\) with positive derivative, and \(T_x\tau_{-1}A_y\) is an analytic bijection from \((0,\infty)\) onto \(\mathbb R\) with positive derivative. Thus the complementary path is either regular on \(\mathbb R\) or diverges to \(-\infty\) at its finite left endpoint.

By Theorem 10, \(W\ge3\). The upper path has the form

\[
U A_d\tau_s T_f V,
\]

where \(V\) consists of at least one ascent, \(U\) of at least one descent, and either may contain the mark if \(s=0\). Otherwise \(s=\pm1\) is the sole translation. The map \(V\) is an increasing analytic bijection of an open ray onto \(\mathbb R\) with positive derivative: each forward step cuts the ray at the unique preimage of \(-2\), and translations preserve surjectivity. The map \(U\) is regular on \(\mathbb R\) with positive derivative.

At \(V(t_0)=-2\) the upper path has finite limit \(U(-2)\) and varies to leading order as a positive multiple of \((t-t_0)^{\ln d/\ln f}\) by Lemma 11 (the shift \(s\) simply multiplies the leading constant by \(d^s\)). The complementary path must be regular at \(t_0\), since divergence at or to its right contradicts equality on the common ray. Thus \(d=f=a\), say. If \(s=0\) the peak pair cancels.

If \(s\ne0\), the complementary path is regular everywhere. With \(X=V(t)\) the recurrence gives

\[
A_a(T_a(X)+s)=A_a\bigl(a^s T_a(X+1)\bigr)-1.
\]

The transformed identity continues to \(X>-3\). At \(X=-3\) the right side has finite limit \(-3\) and leading exponent \(a^s\): indeed \(a^{a^s T_a(X+1)}=T_a(X+2)^{a^s}\), and \(T_a\) has a simple zero at \(-1\). Apply the Abel identity and expand \(A_a\) at zero. Since \(U\) and the complementary path composed with \(V^{-1}\) have positive derivatives there at their respective inputs, \(a^s=1\), a contradiction. \(\square\)

\subsection*{Theorem 14. Width versus length}

If a word of length \(2n\) has germ \(\sigma\), its width satisfies

\[
3\le W\le n-2.
\tag{5.2}
\]

In particular no word of length eight realizes the successor germ. The word must change direction at least three times.

\textbf{Proof.} For a reduced word the lower bound is Theorem 10. Each \(u_i\) is positive, and Lemma 13 requires an extra crossing both at the bottom and at some higher level. Thus \(n\ge W+2\). Each cancellation removes only one intermediate height whose neighbors are one unit away, so it decreases the width by at most one. After \(r\) cancellations we obtain \(W-r\le n-r-2\). Finally, with at most three runs all \(n\) steps of one direction would be consecutive, giving width \(n\). \(\square\)

\subsection*{Proposition 15. A necessary condition for two bases}

Let \(b\ne c\). If a word over these two bases has germ \(\sigma\), then some nonempty contiguous subword of its reduction is defined at \(-2\) using the extended maps and fixes \(-2\). The first applied letter of this subword is an inverse, and the letter applied immediately after the subword is forward.

\textbf{Proof.} Work with the reduced word in application order. It is nonempty since the identity differs from \(\sigma\). The common domain on which all extended steps are defined is an open ray \((l,\infty)\), possibly \(\mathbb R\), since each intermediate function is increasing and unbounded above. The final value is \(x+1\) throughout this ray. Follow the limits of the intermediate values as \(x\downarrow l\).

Suppose first that \(l\) is finite. Some forward letter must receive limiting input \(-2\), since otherwise all steps would extend through \(l\) by induction. At the first such letter the input is analytic at \(l\) with positive derivative. The output tends to \(-\infty\), so an inverse must follow: a forward step would be undefined and a final output of \(-\infty\) is impossible. This pair has form \(A_yT_z\) with \(y\ne z\). Its output approaches \(-2\) with exponent \(\theta=\ln y/\ln z\) by (5.1).

Take the maximal consecutive chain of such pairs at this boundary. Reduction and the two-base assumption force every pair to be \(A_yT_z\): the next forward base cannot be \(y\), and its following inverse base cannot be \(z\). After \(r\ge1\) pairs the output is

\[
-2+C_1(x-l)^{\theta^r}(1+o(1)),\qquad C_1>0.
\]

This follows by applying (5.1) first to an independent argument near \(-2\) and then substituting each preceding output. If no later forward letter receives limiting input \(-2\), the remaining composition is analytic with positive derivative at \(-2\) and preserves the exponent. This contradicts the unit exponent of \(x+1\). Before the next such forward letter there is therefore a nonempty segment after the chain, starting with an inverse by maximality. All its steps are regular at their limiting inputs and it carries \(-2\) to \(-2\), as required.

Now let \(l=-\infty\). The first applied letter must be an inverse. Take the longest initial sequence of pairs consisting of an inverse followed by a forward letter. All pairs are the same \(T_zA_y\) by reduction. As \(v\to-\infty\),

\[
A_y(v)+2=A_y(y^v)+1\sim A_y'(0)y^v,\qquad
T_zA_y(v)=\frac{\ln y}{\ln z}v+O(1).
\]

If these pairs exhaust the word, the limiting slope is a positive power of \(\ln y/\ln z\ne1\), impossible. Otherwise the next letter must be an inverse, since the current limit is \(-\infty\) (also for zero pairs). Its output tends to \(-2\). The next step, if present, must again be an inverse by maximality. To attain final limit \(-\infty\), a later forward letter must receive limiting input \(-2\). The intervening nonempty segment up to but excluding the first such forward letter is regular at the limiting inputs and fixes \(-2\). \(\square\)

For example, \(T_c A_b\) fixes \(-2\) exactly when \(A_b(-2)=A_c(-2)\). Proposition 15 imposes a necessary condition only. It neither guarantees a successor word from a fixed point nor bounds the length of the fixing subword.

With three distinct bases the exponent argument alone can fail. For instance the reduced word \(A_aT_bA_cT_aA_bT_c\) has exponent product \((\ln a/\ln b)(\ln c/\ln a)(\ln b/\ln c)=1\). Theorem 10 excludes this word independently by its width.

\section*{6. Crossing counts and a sharper width bound}

This section uses an additional input. By {[}3, Theorem A{]}, for our analytic branches with positive derivatives and bases above \(\eta\),

\[
A_aT_b(t)-t=P_{a,b}(t)+o(1),
\tag{6.1}
\]

where \(P_{a,b}\) is continuous and one-periodic and is nowhere real analytic for \(a\ne b\). For \(a=b\) take \(P_{a,a}=0\). Section 3 of {[}3{]} establishes convergence. In Section 4 of {[}3{]}, Theorem 4.1 rules out local analyticity of an auxiliary conjugacy. The proof of Theorem A transfers this obstruction to the periodic function for distinct bases, which in particular cannot be constant. Section 5 above needed only boundedness and proved it directly.

For comparison, Justus {[}8, Theorem 5.7{]} states a phase law under Hypotheses 2.2 and 2.4 of that paper. Its full drift \(\Phi_{a,b}\) corresponds to our \(P_{a,b}\), which includes the mean. Proposition 6.4 of {[}8{]} gives the phase composition rule under uniform convergence. We use (6.1) from {[}3, Theorem A{]} and derive the composition formula needed for excursions directly below.

For any reduced successor word with exactly two visits to the minimum, we first match the bases at the two visits. This leaves a conjugacy between the two intervening excursions. We distinguish displacements by their size under this conjugacy. The key is that a vanishing periodic term leaves an error small enough to repeat the comparison at the next level. For related work on regularity of the mixed-base phase map see Justus {[}9{]}. We prove the estimates needed here directly from (6.1) and the recurrence.

We record an elementary sign test used below. The inequality \(P_{a,b}(0)\ne0\) for distinct bases already follows from convergence. Indeed \(d_n=A_a T_b(n)-n\) starts at \(d_0=0\), and for \(X=T_b(n)\),

\[
d_{n+1}-d_n=A_a(b^X)-A_a(a^X).
\]

Thus \(P_{a,b}(0)=\lim d_n\) has the strict sign of \(b-a\). Lemmas 16 and 17 allow arbitrary shifts and use nonconstancy to rule out constant drift. In the marked cycle only one unit shift occurs. In Section 6 the only additional constants to exclude beyond the sign test are \(P_{a,b}\equiv\pm1\). Section 7 uses the stronger fact that \(P_{a,b}\) cannot be constant on any open interval for distinct bases.

\subsection*{Lemma 16. Growth and derivative estimates}

On a sufficiently far tail, for some positive constants depending on the fixed base,

\[
c_1 x^{-2}\le A_a'(x)\le C_1 x^{-1}.
\tag{6.2}
\]

Consequently, if \(x,y\to\infty\) and \(x^\alpha\le y\le x^\beta\) with fixed \(0<\alpha<\beta\), then \(A_a(y)-A_a(x)\to0\).

For \(a\ne b\) and \(s\in\mathbb R\) put \(H=T_b\tau_s A_a\). At least one of \(H,H^{-1}\) exceeds every fixed power along a sequence tending to infinity. For \(\mathcal{L}=H\) or \(H^{-1}\), we have

\[
\mathcal{L}'(x)\ge c_{\mathcal{L}} \mathcal{L}(x)/x^3
\tag{6.3}
\]

eventually, with \(c_{\mathcal{L}}>0\).

\textbf{Proof.} Put \(z=\log_a x\). Differentiation gives \(A_a'(x)=A_a'(z)/(x\ln a)\). For large \(x\) we have \(z\ln a\ge1\) and \(z^2\ln a\le x\). Thus the upper and lower bounds propagate from \(z\) to \(x\). Choose a large threshold \(M\) with \(z<x\) above it and start with bounds on \([\log_a M,M]\). Repeated logarithms reach this interval. For the power comparison take two logarithms of \(x,y\) to base \(a\). Their second logarithms differ by a bounded amount and tend to infinity. Apply the Abel identity twice and the upper derivative bound.

If both \(H\) and its inverse had eventual polynomial upper bounds, \(H(x)\) would lie between two positive powers of \(x\). Thus \(A_b(H(x))-A_b(x)\to0\). But this difference is \(A_a(x)+s-A_b(x)\), which cannot tend to zero by (6.1) at \(x=T_b(t)\). Failure of every polynomial upper bound supplies a sequence with \(H(x_j)>x_j^j\), or the corresponding inverse sequence.

Finally \(T_b'(v)\ge T_b(v)/C_1\) by (6.2). The chain rule gives \(H'(x)\ge c' H(x)/x^2\). The inverse has the same form with the bases interchanged and the shift negated. This proves (6.3). \(\square\)

\subsection*{Lemma 17. Matching the two passages through the minimum}

Write \(H_i=T_{b_i}\tau_{s_i} A_{a_i}\) for \(i=1,2\). Suppose at least one \(a_i\ne b_i\). If

\[
H_1(x)=H_2(x+\epsilon(x))+O(1),\qquad \epsilon(x)=O(1),
\tag{6.4}
\]

then \(a_1=a_2\), \(b_1=b_2\) and \(s_1=s_2\).

\textbf{Proof.} If \(b_1=b_2\), applying the common inverse height map to (6.4) yields \(A_{a_1}(x)-A_{a_2}(x)+s_1-s_2=o(1)\) by (6.2). Equation (6.1) gives the conclusion. If \(a_1=a_2\), use the same argument for the inverses. Set \(y=H_1(x)\), so \(y\) ranges over a tail and \(H_1^{-1}(y)=H_2^{-1}(y+O(1))+O(1)\).

Suppose both pairs differ. Let \(C\) bound the absolute values of \(\epsilon\) and the additive error in (6.4) on a tail. The inequalities \(H_2(x-C)-C\le H_1(x)\le H_2(x+C)+C\) also give the same inequalities with indices reversed by shifting \(x\) by \(\pm C\). By continuity the reversed bounds also give a representation of form (6.4), by choosing a point in the bounded input interval whose image is closest to the desired value. Thus assume \(k=\ln a_1/\ln a_2>1\). The identity \(H_i(a_i^t)=b_i^{H_i(t)}\) holds on a tail. Substitute \(x=a_1^t\) in (6.4), take logarithms and use (6.4) once more at \(t\). With \(\lambda=\ln b_1/\ln b_2\ne1\) this gives

\[
H_2(kt+o(1))=\lambda H_2(t+O(1))+O(1).
\]

Here the input error in \(kt\) is obtained by taking \(\log_{a_2}(a_1^t+O(1))\). Monotonicity gives \(\lambda\ge1\), hence \(\lambda>1\). Choose \(1<k_-<k<k_+\) and \(1<\lambda_-<\lambda<\lambda_+\). For large \(u\),

\[
H_2(k_-u)\le\lambda_+H_2(u),\qquad
H_2(k_+u)\ge\lambda_-H_2(u).
\]

Indeed use \(t=u-C\) for the first bound and \(t=u+C\) for the second after enlarging \(C\) to exceed the bounded input error. Iterating each inequality from a compact interval of positive values bounds \(H_2\) above and below by positive powers, allowing constant factors. The same follows for \(H_1\) by (6.4). This contradicts Lemma 16 for the map with unequal bases. \(\square\)

\subsection*{Lemma 18. Quantitative approximation of excursions}

Let \(G\) be any excursion as in Lemma 13, with finitely many fixed translations allowed. For each fixed base \(c\) there are an integer \(m\ge0\) and a Lipschitz one-periodic function \(P_G\) such that

\[
G(t)=t+P_G(t)+O\!\left(1/T_c(t-m)\right).
\tag{6.5}
\]

The periodic term is unique and independent of \(c\).

\textbf{Proof.} First take \(G=A_aT_b\). We use the maps \(h_n\) of {[}3, Section 3, Proposition 3.1{]}, which gives uniform convergence and a sharper approximation stated below. We include the elementary bounds to make the uniform derivative estimate and the resulting error rate explicit. Put \(\kappa=\log_a b\) and define on a common tail

\[
h_1(x)=\kappa x,\qquad h_{n+1}(x)=\log_a h_n(b^x).
\]

Choose \(M>|\log_a\kappa|+1\) and \(X\) large enough that \(b^x\ge x+1\) for \(x\ge X\) and \(|\log_a(\kappa+z)|\le M\) for \(|z|\le M b^{-X}\), with positive argument. Induction gives \(|h_n(x)-\kappa x|\le M\) there. Also

\[
h_{n+1}'(x)=h_n'(b^x)\frac{\kappa b^x}{h_n(b^x)}.
\]

The ratio is \(1+O(b^{-x})\) uniformly in \(n\). The derivatives are uniformly bounded because iteration gives an upper bound \(\kappa\prod_{j\ge0}(1+C b^{-X-j})<\infty\) after increasing \(X\).

For \(x=T_b(t)\ge X\), the Abel identity gives \(A_a(h_n(x))=A_aT_b(t+n)-n\to t+P_{a,b}(t)\). Thus \(h_n\) converges pointwise to a Lipschitz function \(h\) with \(h(x)=\kappa x+O(1)\). The identity \(P_{a,b}(t)=A_a(h(T_b(t)))-t\) gives Lipschitz continuity on a compact period in the tail and hence on the whole line. Moreover

\[
|P_{a,b}(t)-(A_aT_b(t)-t)|
=|A_a(\log_a h(x))-A_a(\log_a x)|
=O(1/\ln x)=O(1/T_b(t-1))
\]

by (6.2), since the two logarithms differ by a bounded amount.

Cut a general excursion at successive returns to its starting level, keeping translations there as separate factors. Each first return is \(A_i U T_j\) with \(U(y)=y+O(1)\) by Lemma 13. By (6.2) it differs from \(A_i T_j\) by \(O(1/T_j(t))\). Translations have constant periodic term and zero error. The drift bound implies \(T_j(v)\ge T_c(v-k)\) for some integer \(k\ge0\) on a tail. Thus changing base or replacing \(t\) by \(t+O(1)\) in a remainder only requires increasing \(m\).

For successive factors with terms \(P,Q\), the new term is \(P(t)+Q(t+P(t))\). It is Lipschitz and one-periodic. The Lipschitz bound for \(Q\) controls the propagated first error, and the second error is evaluated at \(t+O(1)\). Induction proves (6.5), including the empty product. Two periodic terms differing by \(o(1)\) coincide by evaluation along integer translates. \(\square\)

\subsection*{Lemma 19. Repeated changes of level}

Let \(K_0=T_b A_a\) with \(a\ne b\), and at each step choose arbitrary bases \(c,d\) and put \(K_{r+1}=T_d K_r A_c\). For each fixed \(r\), both \(L=K_r\) and \(L=K_r^{-1}\) satisfy (6.3) and, for every base \(e_0\), integer \(m\ge0\) and \(p>0\),

\[
T_{e_0}(L(x)-m)>x^p\quad\text{eventually}.
\tag{6.6}
\]

If \(a<b\), then \(K_r\) exceeds every fixed power along a sequence. If \(a>b\), the same holds for \(K_r^{-1}\).

\textbf{Proof.} Inversion interchanges the outside bases and inverts the inside map. For the derivative, Lemma 16 starts the induction. With \(y=A_c(x)\) the chain rule and (6.2) give

\[
(T_d K_r A_c)'(x)\ge C\, T_d(K_r(y))\,\frac{K_r(y)}{x^2 y^3}.
\]

Here \(y=O(\ln x)\) and \(K_r(y)\to\infty\), which proves (6.3) at the next step.

For (6.6) at depth zero write \(z=K_0(x)\). Since \(A_a(x)=A_b(z)\le A_a(z)+q\) for a fixed positive integer \(q\), we have \(x\le T_a(A_a(z)+q)\), a \(q\)-fold exponential of base \(a\) in \(z\). After \(q+1\) natural logarithms its \(p\)-th power is \(O(\ln z)\), whereas the same logarithms of \(T_{e_0}(z-m)\) give \((\ln e_0)T_{e_0}(z-m-q-1)+O(1)\), which dominates \(\ln z\) by the recurrence. For the induction, (6.6) with base \(d\) gives \(K_{r+1}(x)=T_d(K_r(y))>y^2\). Drift comparison then gives \(T_{e_0}(K_{r+1}(x)-m)\ge T_c(y+1)=c^x\) eventually.

Finally if \(a<b\), at \(x=T_b(n)\) we have \(K_0(x)\ge T_b(n+d_1)\) with \(d_1>0\) as above. For every \(p>1\), the inequality \(T_b(n+d_1)\le x^p\) along a subsequence would contradict the power comparison in Lemma 16 after applying \(A_b\). To lift this conclusion, use \(K_{r+1}(T_c(t))=T_d(K_r(t))\ge T_c(K_r(t)-m)\) for a fixed \(m\) by drift comparison. Along the given sequence \(K_r(t)-m\ge t+1\), and \(T_c(t+1)=c^{T_c(t)}\) dominates every power of \(T_c(t)\). For \(a>b\) start with the inverse. \(\square\)

\subsection*{Lemma 20. Comparing the two displacements}

Suppose \(L E=F L\) as germs, where \(L=K_r\) or \(K_r^{-1}\) as in Lemma 19 and \(E,F\) are excursions as in Lemma 18. Then \(P_E=P_F=0\).

\textbf{Proof.} For \(K_r E=F K_r\) we test \(E\) first when \(a<b\) and \(F\) first when \(a>b\). After interchanging \((L,E,F)\) with \((L^{-1},F,E)\) if necessary, assume \(L(X_j)>X_j^j\) for some \(X_j\to\infty\).

If \(P_E\) is nonzero somewhere in this orientation, choose \(t_j\in[X_j+1,X_j+2]\) at that phase. By (6.5) the segment from \(t_j\) to \(E(t_j)\) contains a segment of fixed length \(0<\delta<1\) adjacent to \(t_j\). By (6.3),

\[
|F(L(t_j))-L(t_j)|\ge C\delta L(X_j)/(X_j+3)^3,
\]

contrary to bounded displacement. Thus the source has zero periodic term.

Reverse the relation, writing \(M=L^{-1}\). If \(P_F\) is nonzero somewhere, take \(t\) tending to infinity at that phase. The same segment argument, now using only \(M(t-1)>1\), gives

\[
|E(M(t))-M(t)|\ge C'\delta/(t+1)^3.
\]

But (6.5) for \(E\) bounds this by \(O(1/T_c(M(t)-m))=o(t^{-3})\) by (6.6) with \(p=4\). This proves the claim. \(\square\)

\subsection*{Proposition 21. The first crossing count different from two}

For any reduced word with germ \(\sigma\), there is an index \(j\le W\) such that

\[
u_1=\cdots=u_{j-1}=2,\qquad u_j\ge3.
\tag{6.7}
\]

If \(u_1=2\), the mark is away from the minimum. The two passages through the minimum have matching ordered bases when read in opposite directions, and both intervening excursions contain an ascent and have zero periodic term.

\textbf{Proof.} If \(u_1\ge3\) we are done. By Lemma 13 it remains to treat \(u_1=2\). Each descent from level one to zero and immediate return gives a map \(T_b\tau_s A_a\), with \(s=0\) unless the mark lies at that minimum. The rest consists of two possibly empty excursions at level one. Start at the level-one vertex just before the first descent to zero. Traversing the cycle gives, in composition notation, \(E^{-1}H_2^{-1}F H_1=\mathrm{id}\), or

\[
F H_1=H_2 E.
\tag{6.8}
\]

Here \(H_2\) is the reverse of the second passage, \(E\) the reverse of one excursion. A mark at level one is assigned to the corresponding excursion, possibly empty. Inversion preserves excursion shape and reverses the sign of a mark. There is exactly one mark.

Both excursions have bounded displacement by Lemma 13. At least one passage is unmarked and has unequal bases by reduction. Lemma 17 therefore gives \(H_1=H_2=H=T_b A_a\) with \(a\ne b\). Indeed the shifts must agree, so neither passage contains the mark.

Now (6.8) gives \(K_0E=F K_0\). Lemma 20 proves the assertion on both periodic terms.

At step \(r\) we have \(K_r E=F K_r\) for two excursions at level \(r+1\). Together they contain the sole mark and all steps above this level, allowing for reversed traversal. Each has zero periodic term by Lemma 20. Neither can consist solely of the mark, since that would give constant displacement \(\pm1\). Neither can be empty. At step zero an empty unmarked excursion would join two inverse letters with matching bases at the ends of the passages. At subsequent steps it would be the empty interior of a matched return from the preceding step, again giving adjacent inverse letters. Both contradict reduction since the original cut is marked.

Consequently \(u_{r+2}\ge2\), counting first returns in the two excursions (reversal preserves their number). If it is at least three, stop. If it is two, each excursion has exactly one first return and takes the form

\[
\tau_v A_i U T_j\tau_w.
\]

Here \(U\) is the inner excursion and at most one outside shift is nonzero. By Lemma 18 the periodic term is \(v+w+P_{i,j}(t+w)\). Its vanishing forces \(i=j\) by (6.1), then \(v=w=0\). Thus \(E=A_c E' T_c\) and \(F=A_d F' T_d\), with the mark still in one interior. Substitution gives

\[
(T_d K_r A_c) E'=F'(T_d K_r A_c).
\]

This is the next step, with all higher crossings retained. Since the width is finite, two nonempty excursions cannot persist at every level. The process therefore stops at a count of at least three. \(\square\)

\subsection*{Theorem 22. Width and the lower bound of twelve}

Every word of length \(2n\) with germ \(\sigma\) satisfies

\[
3\le W\le n-3.
\tag{6.9}
\]

In particular, every word realizing the successor germ has length at least twelve.

\textbf{Proof.} First assume the word is reduced. Each boundary contributes at least one ascent. If \(u_1\ge3\), there are at least two extra ascents there and at least one higher up by Lemma 13. If \(u_1=2\), Proposition 21 supplies at least two extra ascents higher up in addition to the extra one at the bottom. Hence \(n\ge W+3\). After \(r\) cancellations the width is at least \(W-r\) and the half-length is \(n-r\), so the upper bound holds before reduction as well. Theorem 10 gives balance and \(W\ge3\). \(\square\)

Thus (6.9) improves (5.2) by one. More precisely, for a reduced word and \(j\ge2\) as in (6.7), counting gives \(n\ge2(j-1)+3+(W-j)=W+j+1\).

At length twelve a successor word would already be reduced, since one cancellation would violate the length bound. It would have width three. The only possible crossing counts are \((2,3,1)\), \((3,2,1)\) and \((3,1,2)\) by Lemma 13, (6.7) and \(\sum u_i=6\). Section 7 will rule out all three. In the first case the two visits to the minimum cannot be separated by just one ascent and one descent in either cyclic direction, since both intervening excursions must contain an ascent.

\section*{7. Comparing several first returns}

\textbf{Notation.} Throughout this section, \(T=T_*\) and \(A=A_*\) denote the tetration and its inverse for a fixed reference base \(*\). We write \(T^d\) for its \(d\)-fold iterate.

For an excursion \(G\) let \(\Phi_G(t)=t+P_G(t)\) and write \(\Phi_{a,b}\) for the lift associated with \(A_aT_b\). By Lemma 18 the lifts respect composition, including translations. They are increasing bi-Lipschitz homeomorphisms since the reversed excursion gives a Lipschitz inverse. They commute with integer translations. In particular, \(\Phi_{a,b}\Phi_{b,c}=\Phi_{a,c}\). These statements concern lifts on the line, so an integer translation retains its full value.

We shall use two consequences of Lemma 16. If \(A(v)-A(u)\ge\epsilon>0\) and \(u,v\to\infty\), then \(v>u^p\) eventually for every fixed \(p>1\). Otherwise the power comparison fails along a subsequence. Also \(A(v)=t+O(1)\) implies \(T(t-m)\le v\le T(t+m)\) for a fixed integer \(m\). In particular \(T(t+1)\) absorbs any fixed power of \(T(t)\).

\subsection*{Lemma 23. Separation of return errors}

Write an excursion \(G\) in application order as first returns \(R_i=A_{a_i} E_i T_{b_i}\) interspersed with integer translations, where \(E_i\) is the inner excursion. Let \(Q_i\) be the lift of the prefix immediately before \(R_i\), including any preceding translation. Call a return \emph{active} if \(a_i\ne b_i\) or \(P_{E_i}\not\equiv0\). Put

\[
d_i=\mathbf 1_{\{a_i\ne b_i\}},\qquad
\lambda_i(s)=\Phi_{*,b_i}(Q_i(s))-d_i.
\tag{7.1}
\]

If there is at least one active return and the minimum of \(\lambda_i(s)\) over active returns is attained just once for some \(s\), then for some integer \(m\ge0\) and every sufficiently large integer \(N\) there exists \(t\in[N,N+1]\) with

\[
|G(t)-\Phi_G(t)|\ge 1/T(t+m).
\tag{7.2}
\]

If no return is active, then for some integer \(m\ge0\),

\[
|G(t)-\Phi_G(t)|=O(1/T(T(t-m))).
\tag{7.3}
\]

\textbf{Proof.} Put \(t=N+s\), with \(s\) in a compact subinterval of \((0,1)\). Let \(v_i\) be the actual input of \(R_i\), \(x_i=T_{b_i}(v_i)\) and \(z_i=T_{b_i}(v_i-d_i)\). By (6.5) and (6.1),

\[
v_i=N+Q_i(s)+o(1),\qquad A(z_i)=N+\lambda_i(s)+o(1)
\]

uniformly. The local error is \(e_i=R_i(v_i)-\Phi_{a_i,b_i}(v_i)\). We record its size.

\begin{itemize}
\tightlist
\item
  For \(a=a_i\ne b_i=b\), let \(x=x_i\) and \(\kappa=\log_a b\). In the notation of Lemma 18, {[}3, Proposition 3.1{]} gives \(h(x)=\kappa x+\log_a\kappa+O(b^{-x})\). The ideal output is \(A_a(h(x))\) and the actual output is \(A_a(E_i(x))\). After one logarithm to base \(a\) the arguments differ by a quantity tending in absolute value to \(|\log_a\kappa|>0\), since \(E_i(x)=x+O(1)\). Both logarithms are comparable to \(\log_b x=z_i\). By the Abel identity and (6.2), \(c z_i^{-2}\le |e_i|\le C z_i^{-1}\).
\item
  For \(a_i=b_i\), now \(z_i=x_i\). The same upper bound follows directly from (6.2). If \(P_{E_i}\not\equiv0\), the same lower bound holds whenever \(x_i\) has a fixed phase of nonzero displacement and is sufficiently large. Such an input occurs in every fixed closed phase interval of positive length for \(s\) as \(N\) grows. Indeed \(A(x_i)=N+\Phi_{*,b_i}(Q_i(s))+o(1)\), whose endpoint gap stays positive. The \(x_i\) interval therefore has length tending to infinity, and the actual input varies continuously and increasingly.
\item
  In the remaining case \(E_i(x)-x=O(1/T(x-k))\) by (6.5). Since \(x_i\ge T(t-l)\) for a fixed \(l\), we have \(x_i-k\ge T(t-l-1)\) eventually. This gives the bound in (7.3) for each inactive error.
\end{itemize}

To compare errors, replace the actual factors by their lifts from last to first. The change at step \(i\) is the local error passed through the already replaced suffix, so its absolute value lies between fixed positive multiples of \(|e_i|\). The input at that step is still \(v_i\). Translations contribute no error. This proves (7.3) if all returns are inactive.

Otherwise choose a closed interval of positive length inside \((0,1)\) on which one active index has a strict minimum separated from all other active indices by a positive gap. This is possible by continuity and \(\lambda_i(s+1)=\lambda_i(s)+1\). Choose its lower-bound phase as above if necessary. Every other active \(z_i\) exceeds the minimizing scale to every fixed power. The inactive bounds are smaller than every inverse power of \(T(t+l)\) for each fixed \(l\). Thus the largest contribution dominates the sum of all others in absolute value. Since the minimizing scale is at most \(T(t+l)\) for some \(l\), increasing \(l\) by a fixed integer yields (7.2). \(\square\)

\textbf{Adjacent returns.} Suppose \(R_i,R_k\) are consecutive, with intervening translation by \(q\in\mathbb Z\) (possibly zero). Set \(p=\Phi_{*,b_i}(Q_i(s))\). The cocycle identity gives

\[
\lambda_k(s)-\lambda_i(s)
=\Phi_{*,b_k}\Phi_{a_i,*}(p)-p+q+d_i-d_k.
\tag{7.4}
\]

The composed lift is conjugate to \(\Phi_{a_i,b_k}\) by \(\Phi_{*,b_k}\). Conjugation commutes with integer shifts here. Thus if the difference vanishes on an open interval, \(\Phi_{a_i,b_k}\) agrees there, after change of variable, with an integer translation. By {[}3, Theorem A{]} this forces \(a_i=b_k\) and \(q+d_i-d_k=0\). At an unmarked junction this equality of bases contradicts reduction. This reasoning applies across the cut of a closed identity walk as well, since its total lift is the identity. In a finite family, if no pair of active scales agrees on any open interval, some interval has all active scales distinct, by removing finitely many closed sets with empty interior.

\subsection*{Lemma 24. Three visits to the minimum}

If a reduced successor word has \(u_1=3\), then \(u_2\ge3\). Moreover, if any of the three returns is active, \(u_2\ge4\).

\textbf{Proof.} Start the closed walk at a minimum and keep its original orientation, so the mark has sign \(-1\). The three returns give the identity germ when the mark is included. All three pairs are cyclically adjacent. If all returns are inactive, each has matching outside bases and an inner excursion with zero periodic term. This interior must contain an ascent, since the empty interior violates reduction and the mark alone has nonzero displacement. This proves the claim in this case.

If some return is active, (7.2) is impossible. By (7.4) some pair must agree in scale on an interval at the marked junction, with \(q=-1\), \(d_i=1\) and \(d_k=0\). In application order this pair consists of an unequal-base return, the mark, and an equal-base return. Denote the pair including the mark by

\[
J=A_a U T_a\,\tau_{-1}\, A_a V T_b,\qquad a\ne b.
\]

Here \(V\) and \(U\) are the unmarked inner excursions of the first and second returns, respectively. The third return must have unequal bases, since otherwise the lift of the cycle would be \(\tau_{-1}\Phi_{a,b}\), which is not the identity. Write \(x=T_b(v)\) for the first input after ascent, \(y=\log_a V(x)\), \(\kappa=\log_a b\), \(\gamma=\log_a\kappa\ne0\). The actual and ideal outputs of the pair are exactly

\[
J(v)=A_a(U(y)),\qquad \Phi_J(v)=A_a(\log_a h(x)).
\tag{7.5}
\]

Indeed \(T_a\tau_{-1}A_a\) is the logarithm on a tail. Since \(\log_a h(x)=y+\gamma+O(1/x)\), if \(P_U\not\equiv\gamma\) the pair has the bounds of an active return at scale \(\log_b x\). For the lower bound choose a phase where \(P_U-\gamma\) is nonzero. The variable \(y=\kappa\log_b x+o(1)\) traverses intervals of unbounded length over each fixed input phase interval, just as in Lemma 23. The third scale cannot coincide on an interval with this scale by the unmarked junction preceding the pair. Thus the dominance argument of Lemma 23 applied to these two blocks contradicts the identity. Consequently \(P_U\equiv\gamma\).

A nonzero constant periodic term in an unmarked excursion requires at least two first returns, by (6.1). We show that \(V\) also has a nonzero constant periodic term. By (6.5), \(U(y)=y+\gamma+O(1/T(y-m))\). Since \(a^y=V(x)=x+O(1)\) and \(T(y-m)\) dominates every fixed power of \(a^y\) by the recurrence and superlinear growth, we obtain

\[
a^{U(y)}=\kappa V(x)+o(1),\qquad h(x)=\kappa x+\gamma+o(1).
\]

If \(P_V\not\equiv\gamma/\kappa\), the two arguments differ by a bounded amount and by at least a fixed positive amount at a suitable phase of \(x\). Applying the Abel identity to (7.5) and using (6.2), the pair now has upper error bound \(C/x\) and lower bound \(c/x^2\) at that phase. Its scale has changed from \(\log_b x\) to \(x\), increasing its function in (7.1) by one. Even with this integer change, equality with the third scale on an interval is impossible by (7.4) at the preceding unmarked junction with unequal adjacent labels. Once again one error dominates. Thus \(P_V\equiv\gamma/\kappa\), so \(U\) and \(V\) together require at least four ascents to level two. \(\square\)

\subsection*{Lemma 25. Three crossings above the minimum}

Let \(j\ge2\) be the first index with \(u_j\ne2\) in a reduced successor word. If \(u_j=3\), then \(j<W\) and \(u_{j+1}\ge3\).

\textbf{Proof.} At level \(j-1\), Proposition 21 gives \(K_{j-2}E=F K_{j-2}\) with \(P_E=P_F=0\). The two excursions have one and two first returns in some order. For either excursion, if there is an active return then (7.2) holds. Indeed with two active returns an interval of equality in (7.4) would require a unit shift between them and exactly one unequal-base return. The total lift would then be a unit shift composed with a single unequal-base lift, contrary to zero periodic term. Reversal of the path only changes the sign of the mark.

We show that neither excursion has an active return. Write the oriented relation as \(L U=V L\), allowing inversion of \(K_{j-2}\) and interchange of the excursions. If both have active returns, orient so \(L(N)>N^2\) along unbounded integers \(N\) by Lemma 19 and monotonicity (round the sequence up). Choose \(t\in[N,N+1]\) by (7.2) for \(U\). Since \(U(t)-t=o(1)\), (6.3) yields

\[
|V(L(t))-L(t)|=|L(U(t))-L(t)|\ge c/(t^3 T(t+m)).
\tag{7.6}
\]

Here we used only \(L(t-1)>1\). By (6.5) the left side is \(O(1/T(L(t)-k))\) for some \(k\), contradicting \(L(t)-k\ge t+m+1\) along this sequence.

If just one has active returns, take it as \(U\) irrespective of growth direction. Now (7.3) bounds the left side by \(O(1/T(T(L(t)-k)))\). By (6.6), \(T(L(t)-k)>t^2\) eventually, again contradicting (7.6). Thus all three returns are inactive. Each has matching bases and must contain an inner ascent by the same reduction and mark argument as in Lemma 24. \(\square\)

\subsection*{Lemma 26. Nested returns with distinct outside bases}

Suppose \(U\) is a product of one or more maps

\[
S_i^{-1} C_i S_i,\qquad S_i=T_{b_{i,d}}\cdots T_{b_{i,1}},\qquad d\ge1,
\tag{7.7}
\]

where each \(C_i\) is an excursion and the bases \(b_{i,1}\) are pairwise distinct. For some integer \(m\ge0\),

\[
|U(t)-t|=O(1/T^d(t-m)).
\]

If at least one \(P_{C_i}\) is nonzero, then for every sufficiently large integer \(N\) some \(t\in[N,N+1]\) satisfies \(|U(t)-t|\ge1/T^d(t+m)\). If all \(P_{C_i}\) vanish, the upper bound improves to \(O(1/T^{d+1}(t-m))\) after increasing \(m\).

\textbf{Proof.} Let \(v_i\) be the input to the \(i\)th factor, and \(x_{i,k}\) the value after its first \(k\) ascents. Set \(z_i=x_{i,d}\). The change \(C_i(z_i)-z_i\) is bounded. Passing back through \(d\) inverse maps, (6.2) shows that the absolute contribution of this factor to \(U(t)-t\) lies between

\[
c z_i^{-2d}|C_i(z_i)-z_i|
\quad\text{and}\quad C z_i^{-1}|C_i(z_i)-z_i|.
\]

Indeed the intermediate arguments differ from \(x_{i,k}\) by bounded amounts, all \(x_{i,k}\le z_i\) eventually, and the first inverse contributes an upper factor \(C/z_i\). In particular \(v_i=t+o(1)\) by finite induction. Drift comparison at each step gives \(T^d(t-l)\le z_i\le T^d(t+l)\) for a fixed \(l\). Each bounded input change at a higher step is absorbed by increasing \(l\) by one, using the divergent unit gaps of Theorem 10. This proves the first upper bound. For a vanishing periodic term, (6.5) gives the extra factor \(O(1/T(z_i-k))\), proving the improved estimate for that factor.

For \(t=N+s\) the first ascents satisfy \(A(x_{i,1})=N+\Phi_{*,b_{i,1}}(s)+o(1)\). No two displayed lifts agree on an interval, since composing with the inverse of one would give an unequal-base lift equal to the identity there. Choose a closed phase interval of positive length on which they have a fixed strict order with uniform gaps. Each larger first value exceeds every fixed power of the smaller one. This order and separation persist through the remaining ascents, since \(A(T_b(x))=x+O(1)\). The same argument at the two endpoints for any single chain shows that \(z_i\) sweeps an interval of unbounded length.

Among the indices with nonzero periodic term take the smallest \(z_i\) in this ordering. Choose a point in the interval where \(z_i\) has a fixed phase of nonzero displacement. The lower estimate then dominates all other contributions, since the next larger scale exceeds \(z_i^{2d+1}\) and \(T^{d+1}(t-l')\) dominates every fixed power of \(T^d(t+l)\) for fixed \(l,l'\). The latter follows from \(T(t-l')>t+l+1\) eventually and the recurrence at the last ascent. Increasing \(m\) absorbs the fixed power \(2d\) and constants. \(\square\)

\subsection*{Theorem 27. Some boundary must be crossed upwards at least four times}

Every reduced word with successor germ has \(\max_i u_i\ge4\). More precisely, if the first count different from two is three, some later count is at least four. For all words with successor germ,

\[
3\le W\le n-4,\qquad 2n\ge14.
\tag{7.8}
\]

\textbf{Proof.} Suppose all counts are at most three. Let \(j\) be as in Proposition 21. Then \(u_j=3\). If \(j=1\), Lemma 24 and its proof show that all three returns are inactive. Their product is the identity, with the mark inside one of them. Indeed a mark at their common level would leave a nontrivial translation in the total lift. The three outside bases are pairwise distinct by cyclic adjacency and reduction. If \(j>1\), Lemma 25 gives two products related by \(K_{j-2}E=F K_{j-2}\), containing respectively one and two inactive returns in some order. Again the mark is inside a return because both lifts are the identity. The outside bases in the two-factor product are distinct by reduction.

In either case the three returns have the form (7.7) with \(d=1\) and all \(P_{C_i}=0\). As long as the three inner periodic terms vanish, each \(C_i\) contains an ascent. An empty interior would cancel the immediately enclosing inverse pair, and a translation alone has nonzero periodic term. The cap of three ascents at the next boundary forces exactly one first return in each interior. As in Proposition 21, zero periodic term forces matching outside bases and no shift at that level. Thus (7.7) holds with depth increased by one, retaining the original outside bases. Finite width forces a depth \(d\) at which at least one inner periodic term is nonzero.

For \(j=1\) the lower bound of Lemma 26 contradicts the identity. For \(j>1\) orient the equation as \(L U=V L\) as in Lemma 25. If both products have a nonzero inner term, take the expanding direction along integers \(N\) with \(L(N)>N^2\). Otherwise take the product with a nonzero inner term as \(U\). For the point \(t\in[N,N+1]\) supplied by Lemma 26 the lower bound in (7.6) becomes \(c/(t^3 T^d(t+m))\). In the first case the upper bound is \(O(1/T^d(L(t)-k))\), with \(L(t)-k\ge t+m+1\) along the sequence. In the second it is \(O(1/T^d(T(L(t)-k)))\), with \(T(L(t)-k)>t^2\) eventually by (6.6). Both contradict the lower bound, since \(T^d(v+1)/T^d(v)\) dominates \(v^3\) by the recurrence and the unit gaps. This proves the crossing assertion.

For a reduced word, a count at least four contributes at least three to \(n-W=\sum_i(u_i-1)\). If it occurs at the bottom, Lemma 13 supplies another unit above it. Otherwise \(u_1\ge2\) supplies that unit. Cancellations preserve the upper bound as in Theorem 22, and Theorem 10 gives the lower bound on width. \(\square\)

If the first count different from two is three, Lemmas 24 and 25 also give \(u_{j+1}\ge3\). Counting the initial twos, the three at \(j\) and a later count at least four gives \(n\ge W+j+4\). No enumeration enters either bound. In particular the three length-twelve patterns listed after Theorem 22 all have maximum count three and are excluded.

\subsection*{Proposition 28. A recursive test without a bound on crossing counts}

Cut a reduced marked cycle at the minimum in its original orientation. Regard the resulting excursion as the root of a finite tree. The children of a node \(G\) are the interiors \(E_i\) of its first returns. Assign nonnegative integer depths from the leaves upwards by the following rules, leaving a node unassigned when its applicable rule fails.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  If \(P_G\not\equiv0\), assign depth zero.
\item
  If \(P_G\equiv0\) and there are active returns, assign depth one if the minimum in Lemma 23 is unique at some phase.
\item
  If \(P_G\equiv0\) and no return is active, require at least one child and assigned depths for all children. Let \(r\) be their smallest depth. Consider only the returns whose children have depth \(r\). Assign depth \(r+1\) if their outside bases are pairwise distinct. If any of these bases occurs twice or more, leave the node unassigned.
\end{enumerate}

If the root receives a depth, the word cannot have successor germ. An unassigned root gives no conclusion.

\textbf{Proof.} For any assigned node of depth \(d\), we claim an upper bound \(C/T^d(t-m)\) on absolute displacement and a lower bound \(1/T^d(t+m)\) somewhere in every sufficiently large integer unit interval, with the convention that for \(d=0\) the bounds are positive constants. The integer \(m\) may depend on the node. The first rule follows from periodic approximation, the second from Lemmas 18 and 23.

In the third rule all outside pairs match and all child periodic terms vanish. No translation occurs at the current level, since the sole possible translation would survive in \(\Phi_G\). Thus \(G\) is a product of \(A_{b_i}E_iT_{b_i}\), and the input to each factor is \(v_i=t+o(1)\). Put \(x_i=T_{b_i}(v_i)\). The contribution of this factor has absolute value between \(c x_i^{-2}|E_i(x_i)-x_i|\) and \(C x_i^{-1}|E_i(x_i)-x_i|\) by (6.2). Here \(r\ge1\) by the first rule. Since \(T(t-l)\le x_i\le T(t+l)\) for some \(l\), the inductive upper bounds imply the asserted upper bound at depth \(r+1\).

Restrict the phase of \(t\) to a closed interval of positive length ordering the \(x_i\) of depth-\(r\) children with uniform gaps in \(A(x_i)\), as in Lemma 26. Let \(x\) be the smallest among these. Its range covers a full integer unit interval for all large \(N\), so the inductive lower bound supplies a contribution of at least \(c x^{-2}/T^r(x+m)\). Every other depth-\(r\) child has \(x_i>x^2\), hence a contribution at most \(C/T^r(x^2-m)\). A deeper child has a bound \(C/T^r(T(x_i-m))\), and even for the smallest possible \(x_i\) we have \(T(x_i-m)>x^2\) eventually, since \(x_i\ge T(t-l)\) and \(x\le T(t+l)\). These upper bounds are negligible compared with the chosen lower bound by the unit gap estimate in the proof of Theorem 27. Finally \(x+m+1\le T(t+l+1)\) eventually, so increasing the shift absorbs \(x^2\) and the constants. This proves the induction. An identity germ has no such lower bound. \(\square\)

Applying the test can require deciding identities of phase functions. For example, it rules out any number of active returns at the root if their scale functions are pairwise unequal on every open interval. In the third rule only siblings attaining the smallest depth need distinct labels. A repeated label on two separated branches can prevent this comparison even when adjacent labels differ.

\section*{8. Scope and questions}

Lemma 23 applies to any number of returns. In a closed identity walk with active returns at the minimum, the smallest active scale must be shared at every phase. With four or more returns, nonadjacent scales can agree without an adjacent cancellation. Even when all returns are inactive, their inner excursions can have smaller nonzero errors. With four ascents one of three inner excursions can split into two first returns, so the equal-depth argument in Theorem 27 no longer applies automatically. Neither phenomenon is excluded by (7.8). We do not know whether the length bound is sharp.

For the shortest fixing pattern in Proposition 15, a concrete question is whether \(b\mapsto A_b(-2)\) is injective.

\textbf{Successor on a tail and on the full domain.} Let \(\mathcal G\) be the group of germs at \(+\infty\) generated by all \(T_b\) with \(b\in B\). Does \(\sigma\) belong to \(\mathcal G\)? Even the case of a word using just two distinct bases is open. If \(\sigma\in\mathcal G\), can a word realizing it be chosen with every intermediate step defined on all of \(D\)? By Proposition 6 and the identity theorem, existence of such a global word is equivalent to definability of successor in \(\mathcal N_B\).

Two elementary identities show what would follow from \(\sigma\in\mathcal G\). Write \(\exp_b(x)=b^x\) and \(M_r(x)=rx\) for \(r>0\). As germs,

\[
T_b\sigma A_b=\exp_b,\qquad \exp_a^{-1}\exp_b=M_{\log_a b}.
\]

If \(\sigma\in\mathcal G\), then \(\mathcal G\) contains every positive dilation, since \(\log_a b\) ranges over all positive values as \(a,b\) vary in \(B\). It also contains every real translation, since \(\exp_a^{-1}M_{a^s}\exp_a=\tau_s\) for \(s\in\mathbb R\). For related results on groups generated by other maps, see {[}7{]}.

Allowing several marked translations in a closed walk permits exact cancellation. If \(\log_a b=\log_c d\), then

\[
\bigl(T_a\sigma^{-1}A_a\,T_b\sigma A_b\bigr)
\bigl(T_d\sigma^{-1}A_d\,T_c\sigma A_c\bigr)=\mathrm{id}.
\]

The two factors are dilations with reciprocal multipliers. For \((a,b,c,d)=(2,4,4,16)\) these multipliers are \(2\) and \(1/2\), and the four first returns at the minimum all have unequal outside bases. This identity uses four marked translations. A successor word closes with just one.

Theorem D of {[}3{]} supplies addition on the real line together with two distinct tetrations as partial functions. Here the domain is positive, addition is absent and the bases in \(\mathcal N_I\) are external indices. In \(\mathcal V\) the base itself can be quantified. The results leave open which restrictions of the base variable in that ternary relation retain arithmetic.

\section*{AI assistance}
OpenAI ChatGPT (GPT-6.3 Astra) assisted with mathematical research, proof development, drafting and revision. Anthropic Claude Opus 5.6 reviewed the manuscript, proposed proof arguments and suggested improvements. Google Gemini 3.1 Pro reviewed the manuscript and explored mathematical approaches to the problem.

\end{document}